\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\usetikzlibrary{calc}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dd}{\mathrm d}
\newcommand{\dl}{\dd\log}
\newcommand{\calC}{\mathcal C}
\title[Normalized dilation for a central trinomial sum]{A pairing of rational primitives and the normalized dilation of a central trinomial sum}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\keywords{Central trinomial coefficients, supercongruences, rational functions, Cartier operator}
\subjclass[2020]{Primary 11B65, 11A07. Secondary 11B83, 11S80}
\hypersetup{pdftitle={A pairing of rational primitives and the normalized dilation of a central trinomial sum},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove the normalized congruence of Z.-W. Sun for the alternating sum of the squares of central binomial coefficients times central trinomial coefficients with weight $105k+44$. The result applies to every positive multiplier $n$ and every prime congruent to one modulo three. Starting from a rational certificate of MK-Henry, we express the sum divided by $n^2\binom{2n}n^2$ as two residues. Each residue pairs two substitutions of a single rational primitive. A factorial identity compensates for the central binomial ratio separately in each primitive, even when the multiplier or the central binomial coefficient is divisible by the prime. Extraction of the coefficients at multiples of the prime leaves one Fermat quotient.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For $n\ge0$ write $B_n=\binom{2n}n$, $T(y)=1+y+y^{-1}$ and $T_n=\CT_y T(y)^n$, where $\CT$ denotes the constant coefficient. For $n\ge1$ put
\[
 S_n=\sum_{k=0}^{n-1}(-1)^k(105k+44)B_k^2T_k,\qquad
 a_n=\frac{(-1)^{n-1}S_n}{2nB_n}.
\]
Sun \cite[p.~58, Conjecture~67]{sun} asks for the positivity and integrality of $a_n$ and a dilation law for $S_n$. MK-Henry \cite{henry} proved the first assertion and a prime-length refinement. That refinement includes the case $n=1$ of the dilation law. We use the rational certificate of that proof and verify the needed coefficient identity below. The new step is a change from a single coefficient to a bilinear residue. The argument here requires no upper bound on the valuation of
$n B_n$.

\subsection*{Main results}
For a prime $p$ and an integer $b$ prime to $p$ let
$q_p(b)=(b^{p-1}-1)/p$. We normalize the valuation by $v_p(p)=1$
and write $\Zp$ for its valuation ring in $\mathbb Q_p$. Thus
congruence modulo $p^j$ in $\mathbb Q_p$ means that the difference
belongs to $p^j\Zp$. Write $\dl u=\dd u/u$ for a nonzero rational
function $u$.
\begin{thm}[Normalized dilation]\label{main}
For every positive integer $n$ and every prime $p\equiv1\pmod 3$,
\[
 \frac{S_{pn}-pS_n}{(pn)^2B_n^2}
 \equiv (-1)^n6q_p(3)T_{n-1}\pmod p .
\]
In particular the quotient on the left belongs to $\Zp$.
\hfill\jumpProof{end}
\end{thm}
\begin{cor}[Sun's Conjecture 67]\label{all}
For every $n\ge1$ we have
\[
 a_n\in\mathbb Z_{>0}.
\]
Together with Theorem~\ref{main} this gives both assertions of \cite[Conjecture~67]{sun}.
\hfill\jumpProof{allproof}
\end{cor}

The general mechanism is a congruence for a primitive. Write $f(t)=t/(1-t)^2$ and let $H_n(t)$ be the rational function determined by
\[
 \dd H_n(t)= f(t)^n\dl t,\qquad H_n(0)=0 .
\]
A formula proving existence is given in Section~\ref{diag}.
For each prime $p$ put $R_n=B_{pn}/B_n$ and use the discrete
valuation ring $\mathcal R=\Zp[y]_{(p)}$, whose elements are
polynomials over $\Zp$ divided by polynomials nonzero modulo $p$.
\begin{thm}[Dilation of a primitive]\label{univ}
Let $p$ be an odd prime, $n\ge1$ and $u=u(y)=P(y)/Q(y)$
where $P,Q\in\Zp[y]$ and $P,Q,P-Q$ have nonzero reductions
as polynomials. Set
\[
 E_u=\frac{u(y)^p/u(y^p)-1}{p}.
\]
In $\mathcal R$,
\[
 H_{pn}(u(y))-\frac{H_n(u(y^p))}{pR_n}
 \equiv f(u(y))^{pn} E_u\pmod p .
\]
The difference belongs to this localization although its two summands need not.
\hfill\jumpProof{proofH}
\end{thm}
In the application the denominators remaining after cancellation have unit leading Laurent coefficients at zero. We give the details needed to pass to residues in Section~\ref{pair}.

\subsection*{Comparison with the prime-length formula}
The result \texttt{a181147\_full} of MK-Henry \cite{henry} includes
\[
 a_p\equiv 5+6\left(\frac p3\right)(2-3^{p-1})\pmod{p^2}
 \qquad (p>3),
\]
where the Legendre symbol is $1$ on primes congruent to $1$ modulo
$3$ and $-1$ on those congruent to $2$. In the former case the
right side is $11-6p q_p(3)$. Pairing $j$ and $p-j$ shows that
$\sum_{j=1}^{p-1}1/j\equiv0\bmod p$, so
\[
 B_p=2\prod_{j=1}^{p-1}(1+p/j)\equiv2\pmod{p^2},\qquad
 S_p=2p B_p a_p\equiv44p-24p^2q_p(3)\pmod{p^3}.
\]
Since $S_1=44$ and $B_1^2=4$, this gives precisely the specialization
$n=1$ of Theorem~\ref{main}. We use the coefficient certificate
below to establish the assertion for all multipliers, including
ones for which the denominator contains powers of $p$ beyond $p^2$.

\section{Proof strategy and dependencies}
A certificate gives the coefficient formula for $a_n$. Keeping the second variable as a Laurent parameter exhibits two kernels. An integration by parts on each kernel supplies both factors of $n B_n$ before dilation. We apply Theorem~\ref{univ} to each side of the residue pairing. A second integration by parts puts its error terms in integral form. Finally a coefficient calculation on sixth roots of unity evaluates the surviving residue.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\footnotesize,
 box/.style={draw,rounded corners=2pt,align=center,inner sep=5pt},
 ext/.style={box,dashed,draw=citeblue},
 result/.style={box,thick,fill=black!7}]
\node[ext] (cert) at (-3.2,0) {MK-Henry \cite{henry}\\rational certificate};
\node[box] (co) at (-3.2,-1.45) {Lemma~\ref{co}\\diagonal coefficient};
\node[box] (h) at (3.2,0) {Lemma~\ref{coefh}\\factorial ratio};
\node[result] (un) at (3.2,-1.45) {Theorem~\ref{univ}\\primitive dilation};
\node[box] (rp) at (-3.2,-2.9) {Lemma~\ref{rep}\\two residues};
\node[box] (pa) at (3.2,-2.9) {Lemma~\ref{pairlem}\\pairing error};
\node[box] (ct) at (3.2,-4.35) {Lemma~\ref{cart}\\coefficient extraction};
\node[result] (a) at (0,-5.85) {Theorem~\ref{main}\\normalized sum};
\node[result] (b) at (-4.6,-5.85) {Corollary~\ref{all}\\full statement};
\draw[->] (cert)--(co);\draw[->] (co)--(rp);
\draw[->] (h)--(un);\draw[->] (un)--(pa);
\draw[->] (rp)--(a);\draw[->] (pa.west)--(0.65,-2.9)--(a.north);
\draw[->] (ct)--(a);\draw[->] (a)--(b);
\draw[->] (co.west) -- (-6.35,-1.45) |- (b.west);
\end{tikzpicture}
\end{center}
Thin borders indicate intermediate results. Shaded boxes indicate main statements. The dashed box gives the source of a certificate verified here. Each arrow points from an input to its use.

\section{From the diagonal to two residues}\label{diag}
We include the certificate because its two denominators determine the substitutions in the rest of the proof. Use independent variables $u,r$, let $v=r/u$ and set
\[
 \begin{aligned}
 D&=1-2r-3r^2,& F&=(1-4u)^{-1/2}D^{-1/2},\\
 P&=1+r-v,& Q&=(1-2r)^2+3v(1+r),\\
 J&=11+\frac{5v-20r}{P}
        +\frac{24r^2-18rv+60r-18v}{Q}.
 \end{aligned}
\]
Expand in $r$ first, with Laurent series in $u$ as coefficients. The binomial theorem gives $[u^i](1-4u)^{-1/2}=B_i$. Also, by expanding in $(y+y^{-1})r/(1-r)$,
\[
 \sum_{i\ge0}T_i r^i=\CT_y(1-rT(y))^{-1}
 =\frac1{1-r}\sum_{j\ge0}B_j\left(\frac{r}{1-r}\right)^{2j}
 =D^{-1/2}.
\]

\begin{lemma}[MK-Henry's coefficient formula]\label{co}
For $n\ge1$,
\[
 2a_n=[u^n r^{n-1}]JF.
\]
\end{lemma}
\begin{proof}
We verify the certificate from \cite{henry} after the substitution $r=uv$. The source credits the certificate strategy to earlier work by Claude on OEIS A336981 and A336982. The corresponding lemmas are \texttt{rational\_certificate} and \texttt{lift\_coefficient}. Use
\[
 G=\frac{5r+10}{P}+\frac{(1-3r)(12-6r)}Q,\qquad
 L=\frac{(1-2r)(2r-4)(4r+1)}{(1+r)Q}-\frac6{1+r}+\frac{5r+10}P .
\]
Put $\alpha=-u\partial_u$ at fixed $r$ and $\beta=-r\partial_r$ at fixed $u$, and define
\[
 \begin{aligned}
 E&=44r+v\big((1-2u)G+(1-4u)\alpha G\big)+(1-r)L+D\beta L,\\
 I&=v(1-4u)G+DL.
 \end{aligned}
\]
Then
\begin{equation}\label{rat}
 E=2vJ,\qquad (4+ur)E-2I=210r .
\end{equation}
We give the cancellations by denominator. Substituting $v=1+r-P$ in the first numerator of $J$ and $3v(1+r)=Q-(1-2r)^2$ in the second removes the constants $5$ and $6$ from $11$. Thus
\[
 J=J_P+J_Q,\qquad
 J_P=\frac{5(1-3r)}{P},\qquad J_Q=\frac{6(8r^2+6r+1)}{Q}.
\]
Split $G$ and $L$ into the terms containing $P$ or $Q$ in their denominators and a remainder indexed by $0$, so $G_0=J_0=0$ and $L_0=-6/(1+r)$. Let $E_d$ be the contribution from $G_d,L_d$ to $E-44r$, and $I_d$ their contribution to $I$. The quotient rule uses
\[
 \alpha P=-v,\quad \alpha Q=3v(1+r),\quad
 \beta P=v-r,\quad \beta Q=4r(1-2r)-3v(1+2r).
\]
Collecting the terms over $P^2$, $(1+r)^2 Q^2$ and $(1+r)^2$, respectively, and using $uv=r$, gives
\[
\begin{array}{c|cc}
 d&E_d-2vJ_d &(4+ur)vJ_d-I_d\\ \hline
 P&10(1-3r)&5(13r-2)\\[2pt]
 Q&-4(2r+1)(4r+1)/(1+r)&2(29r+2)\\[2pt]
 0&6(3r^2-1)/(1+r)&6(1-3r)
\end{array}
\]
The columns sum to $-44r$ and $105r$. Adding back $44r$ in the first calculation and doubling the second now proves \eqref{rat}. Both identities are checked independently in the supplement.

The product rule gives
\[
 (E-44r)F=\alpha(v(1-4u)GF)+(1+\beta)(DLF).
\]
Indeed $\alpha(v)=v$, $\alpha((1-4u)^{1/2})=2u(1-4u)^{-1/2}$ and $(1+\beta)D^{1/2}=(1-r)D^{-1/2}$. Define $e_j=[u^jr^{j+1}]EF$ and $i_j=[u^jr^{j+1}]IF$ for $j\ge0$. On the monomial $u^jr^{j+1}$, both $\alpha$ and $1+\beta$ act by the scalar $-j$. In the second equation of \eqref{rat} the factor $ur$ lowers both indices in the coefficient extraction by one. We obtain
\[
 e_j+j i_j=44 B_jT_j,\qquad 4e_j+e_{j-1}-2i_j=210 B_jT_j\quad(j\ge1),
\]
where the first identity holds also for $j=0$. Eliminating $i_j$ gives
\[
 (4j+2)e_j+j e_{j-1}=(210j+88)B_jT_j .
\]
On the other hand, multiplying $S_{j+1}-S_j$ by $(-1)^j$ gives
\[
 2(j+1)B_{j+1}a_{j+1}+2jB_j a_j=(105j+44)B_j^2 T_j .
\]
Divide by $B_j$ and multiply by two. Since $B_{j+1}/B_j=2(2j+1)/(j+1)$, the resulting recurrence is the one above for $e_j=4a_{j+1}$. The initial values agree at $e_0=44=4a_1$, so the equality holds for every $j$. Finally $v=r/u$ and $E=2vJ$ imply
\[
 4a_{j+1}=2[u^{j+1}r^j]JF ,
\]
which gives the asserted coefficient after setting $n=j+1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{all}]\phantomsection\label{allproof}
At any fixed degree in $r$ the coefficients of $J$ are integral polynomials in $u^{-1}$ by geometric expansion. To reach $u^n$ in $JF$ requires $B_i$ with $i\ge n$, hence an even coefficient since $B_i=2\binom{2i-1}{i-1}$. Lemma~\ref{co} gives integrality. The walks counted by $T_k$ can be prolonged by one zero step, so $T_{k+1}\ge T_k\ge1$. The unsigned terms of $S_n$ strictly increase since
$B_{k+1}/B_k=2(2k+1)/(k+1)\ge2$ and the positive linear weight
increases as well. Pairing from the end proves positivity after multiplication by $(-1)^{n-1}$. This proves the first assertion of Corollary~\ref{all}, whose remaining assertion is Theorem~\ref{main}.
\end{proof}

Existence and uniqueness of the rational primitive introduced in Section~1 follow by substituting $W=(1+t)/(1-t)$. Then
\[
 t=\frac{W-1}{W+1},\qquad f(t)=\frac{W^2-1}4,\qquad
 \dl t=\frac{2\dd W}{W^2-1}.
\]
The lower limit $t=0$ corresponds to $W=1$. Hence
\begin{equation}\label{prim}
 H_n(t)=\frac{2}{4^n}\int_1^W (v^2-1)^{n-1}\dd v .
\end{equation}
The integral is that of a polynomial over $\mathbb Q$. The derivative
and the prescribed value at zero determine the primitive uniquely.
The only variable denominator is a power of $1-t$.

Write $A(x)=2+x+x^{-1}$, take $e^2=-3$ and $\omega=(e-1)/2$. The two pairs of rational functions and their weights are
\begin{equation}\label{choices}
\begin{aligned}
 z_1&=y,& w_1&=1-\frac1{A(y)},& c_1&=-5,\\
 z_2&=-\frac3{A(y)},&
 w_2&=\frac{(1+\omega y)^2(1-\omega y)}
               {(1+\omega^2 y)^2(1-\omega^2 y)},& c_2&=6/e .
\end{aligned}
\end{equation}
Let $s_i=-z_i$ and write $\Res$ for the residue at $y=0$. Thus $\Res g(y)\dl y=\CT_y g(y)$.
\begin{lemma}[Pairing formula]\label{rep}
For every $n\ge1$ one has
\begin{equation}\label{pairing}
 \frac{S_n}{n^2 B_n^2}
   =\sum_{i=1}^2 c_i\,\Res H_n(w_i)\dd H_n(s_i).
\end{equation}
\end{lemma}
\begin{proof}
To extract $u^n$ in Lemma~\ref{co}, replace $u$ by $1/A(x)$ in $J$ and take $\CT_x A(x)^n$ times that expression, since $\CT_x A(x)^{n+j}=B_{n+j}$. More explicitly write $J=\sum_{j,h\ge0}j_{jh} r^j u^{-h}$,
with finitely many $h$ for any fixed $j$. Then
\begin{align*}
 [u^n r^{n-1}]JF
 &=\sum_{j=0}^{n-1}\sum_h j_{jh}B_{n+h}T_{n-1-j}\\
 &=\CT_y\CT_x A(x)^nT(y)^{n-1}
        J\big(1/A(x),1/T(y)\big).
\end{align*}
In this formula the arguments of $J$ mean $u,r$. Terms with
$j\ge n$ give zero since
$T(y)^{n-1-j}=y^{j+1-n}(1+y+y^2)^{n-1-j}$ starts with positive
degree in $y$. Hence the substitution is valid in the iterated
Laurent expansion and only finitely many terms enter the extraction.

Define
\[
 K(z,x)=\frac{1-z^2}{(1-xz)(1-z/x)}
       =1+\sum_{m\ge1}z^m(x^m+x^{-m}).
\]
Use $J=J_P+J_Q$ from the proof of Lemma~\ref{co}, with $r=1/T(y)$ and $v=rA(x)$. Factoring the two denominators gives
\[
 rJ=\frac{-5y(y-1) K(z_1,x)}{(y+1)(y^2+y+1)}
     +\frac{6y(y^2+3y+1) K(z_2,x)}{y^4+y^2+1}.
\]
Indeed $P=(1-xy)(1-y/x)/(yT(y))$ and $Q=A(y)^2(1-xz_2)(1-z_2/x)/T(y)^2$.
To identify the coefficients as logarithmic derivatives, use $w_1=(1+y+y^2)/(1+y)^2$ and put $D_y=y\,\dd/\dd y$. Then
\begin{align*}
 D_y\log w_1&=\frac{y(1+2y)}{1+y+y^2}-\frac{2y}{1+y}
 =\frac{y(y-1)}{(1+y)(1+y+y^2)},\\
 D_y\log w_2&=2\left(\frac{\omega y}{1+\omega y}-\frac{\omega^2 y}{1+\omega^2 y}\right)
 -\left(\frac{\omega y}{1-\omega y}-\frac{\omega^2 y}{1-\omega^2 y}\right)\\
 &=e y\left(\frac{2}{1-y+y^2}-\frac{1}{1+y+y^2}\right)
 =\frac{ey(y^2+3y+1)}{1+y^2+y^4}.
\end{align*}
Here $\omega-\omega^2=e$. Thus $rJ\dl y=\sum_i c_i K(z_i,x)\dl w_i$. Furthermore
\[
 f(w_i)=A(z_i)T(y),\qquad f(s_i)=-1/A(z_i).
\]
For the first pair $f(w_1)=A(y)(A(y)-1)$ and $A(y)-1=T(y)$.
For the second pair, put $a=A(y)$ and
$D_i=(1+\omega^iy)^2(1-\omega^iy)$ for $i=1,2$. Expanding gives
\[
 D_2-D_1=-ey(1+y),\qquad
 D_2+D_1=2-y+y^2-2y^3=(1-y)(2+y+2y^2).
\]
Since $w_2=D_1/D_2$, this yields
\[
 \frac{1+w_2}{1-w_2}=\frac{(2a-3)(y-1)}{e(y+1)},\qquad
 f(w_2)=-\frac{(a-3)^2(a-1)}{3a}.
\]
Indeed
$(y-1)^2/(y+1)^2=(a-4)/a$ and
$(2a-3)^2(a-4)+3a=4(a-3)^2(a-1)$.
Since $A(-3/a)=-(a-3)^2/(3a)$, the displayed expression for
$f(w_2)$ agrees with $A(z_2)T(y)$. The other equality in each
pair follows from $f(-z)=-z/(1+z)^2$.

Set $R(z)=\CT_x A(x)^n K(z,x)=B_n+2\sum_{m=1}^n\binom{2n}{n-m}z^m$. Write $b_m=[z^m]R$. In $(1+z)zR'-n(z-1)R$ the coefficient of $z^m$ for $m\ge1$ is
\[
 (n+m)b_m-(n-m+1)b_{m-1}.
\]
For $2\le m\le n$ the adjacent binomial ratio makes it zero. The coefficient at $m=n+1$ vanishes as well. At $m=1$ the factor two is absent from $b_0$, leaving $nB_n$, equal to the constant term. As $zA'(z)/A(z)=(z-1)/(z+1)$, we obtain
\[
 (1+z)zR'(z)-n(z-1)R(z)=n B_n(1+z),
 \qquad \dd(R/A^n)=n B_n A^{-n}\dl z .
\]
The original extraction has the factor $T(y)^{n-1}J=T(y)^n rJ$.
Replacing $T(y)^n\dl w_i$ by $A(z_i)^{-n}\dd H_n(w_i)$ now gives
\[
 2a_n=\sum_i c_i\,\Res\frac{R(z_i)}{A(z_i)^n}\dd H_n(w_i)
     =-n B_n(-1)^n\sum_i c_i\,\Res H_n(w_i)\dd H_n(s_i).
\]
The last equality uses the zero residue of a derivative to move $\dd$ onto $R(z_i)/A(z_i)^n$. Since $\dl s_i=\dl z_i$ and $f(s_i)=-1/A(z_i)$, the resulting differential is $(-1)^nnB_n\dd H_n(s_i)$. Substituting the definition of $a_n$ proves \eqref{pairing}.
\end{proof}

\section{A factorial identity at arbitrary precision}\label{fact}
The denominator $k$ in a primitive can cost arbitrarily many digits. The following argument keeps this denominator throughout.

\begin{lemma}\label{coefh}
For $p$ odd and $n\ge1$, $R_n$ is a unit congruent to $1$ modulo $p$, and
\[
 H_{pn}(t)-\frac{H_n(t^p)}{pR_n}\in
 p\Zp[t,(1-t)^{-1},(1-t^p)^{-1}] .
\]
\end{lemma}
\begin{proof}
The expansion at $t=0$ gives
\[
 H_n(t)=\sum_{k\ge n}\frac{1}{k}\binom{k+n-1}{2n-1}t^k.
\]
Indeed $(1-t)^{-2n}=\sum_{m\ge0}\binom{2n+m-1}{2n-1}t^m$
and integration of $t^n(1-t)^{-2n}\dl t$ divides the coefficient
at $k=m+n$ by $k$. For $p\nmid k$, reduction gives
$[t^k]f(t)^{pn}\equiv[t^k]f(t^p)^n=0\bmod p$, and division by
$k$ preserves this congruence. For $k\ge n$, cancellation of multiples of $p$ in the factorials gives
\[
 \frac{\binom{p(k+n)-1}{2pn-1}}{\binom{k+n-1}{2n-1}}
 =
 \frac{\binom{p(k+n)}{2pn}}{\binom{k+n}{2n}}
 =
 \frac{\prod_{j=-n}^{n-1} g(j+k)}{\prod_{j=0}^{2n-1}g(j)},
 \qquad g(X)=\prod_{i=1}^{p-1}(pX+i).
\]
The constant term of $g$ is a unit. The linear coefficient belongs to $p^2\Zp$ by pairing $i$ with $p-i$ in $\sum 1/i$, and all higher coefficients have at least two factors of $p$. Hence $g(j+k)-g(j)\in p^2k\Zp$. To keep the full factor $k$, replace $g(j+k)$ by $g(j)$ one factor at a time. Indeed if $d_i=g(i+k)$ and $e_i=g(i)$ then
\[
 \prod_{i=-n}^{n-1}d_i-\prod_{i=-n}^{n-1}e_i
 =\sum_{j=-n}^{n-1}(d_j-e_j)
   \left(\prod_{-n\le i<j}d_i\right)
   \left(\prod_{j<i<n}e_i\right).
\]
Every factor other than the indicated difference is a unit. Reflection $i\mapsto p-i$ gives $g(-1-j)=g(j)$, so
\[
 \prod_{j=-n}^{n-1}g(j+k)
 \equiv\prod_{j=0}^{n-1}g(j)^2 \pmod{p^2 k\Zp}.
\]
Since
\[
 R_n=\frac{\prod_{j=0}^{2n-1}g(j)}{\prod_{j=0}^{n-1}g(j)^2}\equiv1\pmod p ,
\]
the displayed ratio of binomial coefficients differs from $1/R_n$ by an element of $p^2k\Zp$. Division by $pk$ now gives precisely the required factor of $p$ at index $pk$. These series congruences imply the asserted rational identity with integral coefficients after clearing powers of $1-t$ and $1-t^p$, the only variable denominators by \eqref{prim}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{univ}]\phantomsection\label{proofH}
Write $b=u(y^p)$, so $u(y)^p=b(1+pE_u)$. In $\mathcal R$ a fraction with denominator nonzero modulo $p$
is a unit precisely when the numerator remains nonzero.
The hypotheses ensure that $u,1-u,b,1-b,1-u^p$ are units.
Indeed reduction gives $\overline u^{\,p}=\overline b$ because the
coefficient field is $\mathbb F_p$, so $(u^p-b)/(pb)=E_u$ lies
in $\mathcal R$. Expand the derivative in the auxiliary variable $v$ using
\[
 \frac{\dd}{\dd v}H_n(b(1+v))
   =\frac{b^n(1+v)^{n-1}}{(1-b-bv)^{2n}} .
\]
All its coefficients belong to the localization, and the constant is $f(b)^n$. Integrating termwise at $v=pE_u$ gives
\[
 H_n(u^p)-H_n(b)\equiv p E_u f(b)^n\pmod{p^2},
\]
since $j-v_p(j)\ge2$ for $j\ge2$ at odd $p$ and tends to infinity. One may work in the $p$-adic completion for this substitution and contract the congruence back by valuation. Lemma~\ref{coefh} applies to $u$. Combine the two terms before reduction.
\begin{align*}
 H_{pn}(u)-\frac{H_n(b)}{pR_n}
 &=\left(H_{pn}(u)-\frac{H_n(u^p)}{pR_n}\right)
       +\frac{H_n(u^p)-H_n(b)}{pR_n}\\
 &\equiv R_n^{-1} E_u f(b)^n
 \equiv E_u f(u)^{pn}\pmod p.
\end{align*}
Here $R_n\equiv1\pmod p$ and $f(b)^n\equiv f(u)^{pn}\pmod p$.
This proves Theorem~\ref{univ}.
\end{proof}

\section{The error of the pairing}\label{pair}
Fix $p\equiv1\pmod3$. Choose a primitive cube root $\omega\in\Zp$ by lifting a nontrivial root of $X^3-1$ in $\mathbb F_p$, possible since the derivative is a unit. Take $e=2\omega+1$. In what follows $w,s$ denote $w_i,s_i$ from \eqref{choices} for a common index. The functions $w,s,1-w,1-s$ have unit leading coefficients at $y=0$. In fact $s$ starts with $-y$ or $3y$, while $1-w$ starts with $y$ or $-e y$. In contrast, the lowest coefficient of $1-w^p$ can be divisible by $p$. We therefore use the congruence of Theorem~\ref{univ} only after cancelling that intermediate denominator.
 
More explicitly, put $u^\sigma=u(y^p)$ for any rational function $u$. Both
\[
 \delta_u=H_{pn}(u)-\frac{H_n(u^\sigma)}{pR_n},
 \qquad f(u)^{pn}E_u
\]
have denominators, apart from scalar factors, composed solely of the numerators and denominators of $u,u^\sigma,1-u,1-u^\sigma$. Each factor has unit leading coefficient for the indicated $w,s$. To see this in the presence of scalar denominators, choose a
product $D(y)$ of those factors which clears all variable
denominators. Since $D$ reduces to a nonzero polynomial, it has
valuation zero in $\mathcal R$. Then
\[
 D(y)(\delta_u-f(u)^{pn}E_u)\in p\mathcal R\cap\mathbb Q_p[y]
       =p\Zp[y].
\]
The equality follows by factoring the minimum valuation out of the
coefficients of any nonzero polynomial. The remaining polynomial
has a nonzero reduction and hence is a unit in $\mathcal R$. Re-expanding the inverses at zero now preserves the congruence in Laurent series. In particular each $\delta_u$ is integral as a Laurent series.

\begin{lemma}\label{pairlem}
For $I_n(w,s)=\Res H_n(w)\dd H_n(s)$ one has
\begin{align}
 R_n^2 I_{pn}(w,s)-\frac{I_n(w,s)}p
 &\equiv\Res (-T(y))^{pn}
  \left(E_w\dl s-E_s\frac{\dl w^\sigma}p\right)\pmod p .\label{err}
\end{align}
\end{lemma}
\begin{proof}
The residue of a one-form pulled back by $y\mapsto y^p$ is $p$ times the original residue, by inspection of its Laurent expansion. Put $D_u=H_n(u^\sigma)/(pR_n)$. The pullback rule gives
$\Res D_w\dd D_s=I_n(w,s)/(pR_n^2)$. As $H_{pn}(u)=D_u+\delta_u$,
\[
 I_{pn}(w,s)-\frac{I_n(w,s)}{pR_n^2}
 =\Res \delta_w\dd H_{pn}(s)+\Res D_w\dd\delta_s .
\]
The residue of $\dd(D_w\delta_s)$ vanishes, so the right side becomes
\[
 \Res\delta_w\,\dd H_{pn}(s)-
 \Res \delta_s\,\frac{\dd H_n(w^\sigma)}{pR_n}.
\]
Both displayed differentials including their scalar factors are integral since $\dl w^\sigma/p=(yw'/w)(y^p)\dl y$ with the argument understood as substitution in the logarithmic derivative $yw'(y)/w(y)$. Multiply by $R_n^2$ before reducing either residue.
Using Theorem~\ref{univ} and $R_n\equiv1\bmod p$ gives
\[
 \Res f(w)^{pn}E_w f(s)^{pn}\dl s
 -\Res f(s)^{pn}E_s f(w^\sigma)^n\frac{\dl w^\sigma}{p}
 \pmod p .
\]
In this expression $f(w^\sigma)^n\equiv f(w)^{pn}\pmod p$
and $f(w)f(s)=-T(y)$. This proves \eqref{err}.
\end{proof}

\section{Extraction at multiples of the prime}\label{extraction}
For a form $L=\sum_j \ell_j y^j\dl y$ over $\mathbb F_p$ write
\[
 \calC L=\sum_j\ell_{pj}y^j\dl y.
\]
Then $\Res g(y)^p L=\Res g(y)\calC L$ for every Laurent polynomial over $\mathbb F_p$ by matching exponents. All reductions in this section take place after the Laurent expansion justified in Section~\ref{pair}.

\begin{lemma}\label{cart}
With $w_i,s_i,c_i$ as in \eqref{choices},
\[
 \calC\left(E_{w_1}\dl s_1-E_{s_1}\frac{\dl w_1^\sigma}p\right)=0,
 \qquad
 c_2\calC\left(E_{w_2}\dl s_2-E_{s_2}\frac{\dl w_2^\sigma}p\right)
  =\frac{6q_p(3)}{T(y)}\dl y .
\]
\end{lemma}
\begin{proof}
Modulo $p$, $E_{uv}=E_u+E_v$ by multiplication, $E_y=0$, and $E_b=q_p(b)$ for a constant integer unit $b$. For a sixth root of unity $a$ in $\Zp$, write $E_a^*=E_{1-ay}$. Since $a^p=a$,
\[
 E_a^*\equiv -\frac{\sum_{j=1}^{p-1}a^j y^j/j}{1-ay^p}\pmod p .
\]
This uses $(-1)^j\binom pj/p\equiv-1/j$ for $0<j<p$. Thus $\calC(E_a^*\dl y)=0$. The first pair gives zero since $s_1=-y$ and $w_1=(1-\omega y)(1-\omega^2 y)/(1+y)^2$.

For the second pair put
\[
 m_{-\omega}=2,\quad m_{-\omega^2}=-2,\quad
 m_\omega=1,\quad m_{\omega^2}=-1.
\]
Then $w_2=\prod_{a}(1-ay)^{m_a}$ and $s_2=3y/(1+y)^2$. In particular $\calC(E_{s_2}\dl y)=q_p(3)\dl y$. The coefficient at $y^\ell\dl y$, $\ell\ge1$, of $-\calC(E_{s_2}\dl w_2^\sigma/p)$ is consequently
\[
 q_p(3)\sum_a m_a a^\ell ,
\]
because $\dl w_2^\sigma/p$ involves only powers of $y^p$. There is no constant term.

For $b=-1$ the product $E_a^*\dl(1-by)$ has coefficient at $y^{p\ell}\dl y$ given by
\[
 \sum_{j=1}^{p-1}\frac{a^jb^{p-j}}{j}
         \sum_{m=0}^{\ell-1}a^m b^{\ell-1-m}
 = b\,L(a/b)\frac{a^\ell-b^\ell}{a-b},
 \qquad L(x)=\sum_{j=1}^{p-1}\frac{x^j}j .
\]
Indeed the possible exponents from the first factor are $j+pm$ and the second factor begins at exponent one. Since $\dl s_2=\dl y-2\dl(1+y)$, the coefficient at $y^\ell\dl y$ of $\calC(E_{w_2}\dl s_2)$ is
\[
 2\sum_a m_a\frac{L(-a)}{1+a}(a^\ell-(-1)^\ell).
\]
For the chosen lifts $L(-a)\equiv(1+a-(1+a)^p)/p\pmod p$ by binomial expansion. When $a=\omega,\omega^2$, $1+a$ is a sixth root of unity and this vanishes. For $a=-\omega,-\omega^2$ one has $(1+a)^2=3a$, hence
\[
 (1+a)^{p-1}=(-3)^{(p-1)/2}\equiv
 1+\tfrac12p q_p(3)\pmod{p^2}.
\]
Indeed $a=-\omega^i$ for $i=1,2$ and $(p-1)/2$ is divisible
by three, so $(3a)^{(p-1)/2}=(-3)^{(p-1)/2}$. This last power
is $1$ modulo $p$ since $-3=e^2$. Squaring it gives $3^{p-1}$, proving the last congruence. It follows that $L(-a)/(1+a)=-q_p(3)/2$ in these two cases. The terms in $(-1)^\ell$ cancel because the two multiplicities sum to zero. Thus the contribution from $E_{w_2}\dl s_2$ is
\[
 -q_p(3)\big(2(-\omega)^\ell-2(-\omega^2)^\ell\big).
\]
This cancels exactly the two terms with negative roots from
$q_p(3)\sum_a m_a a^\ell$. The remaining terms give
$q_p(3)(\omega^\ell-\omega^{2\ell})$. Finally
\[
 \sum_{\ell\ge1}(\omega^\ell-\omega^{2\ell})y^\ell
 =\frac{e y}{1+y+y^2}=\frac{e}{T(y)}.
\]
Multiplication by $6/e$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]\phantomsection\label{end}
Apply Lemma~\ref{rep} at $pn$ and $n$ before reducing any expression. The identity $R_n=B_{pn}/B_n$ gives
\begin{align*}
 \frac{S_{pn}-pS_n}{(pn)^2B_n^2}
 &=R_n^2\frac{S_{pn}}{(pn)^2B_{pn}^2}
   -\frac{1}{p}\frac{S_n}{n^2 B_n^2}\\
 &=\sum_{i=1}^2 c_i\left(R_n^2 I_{pn}(w_i,s_i)-\frac{I_n(w_i,s_i)}p\right).
\end{align*}
Lemma~\ref{pairlem} makes each parenthesis integral. In \eqref{err} take $g=(-T(y))^n$ in the extraction rule and use Lemma~\ref{cart}. The resulting residue is
\[
 \Res (-T(y))^n \frac{6q_p(3)}{T(y)}\dl y
   =(-1)^n6q_p(3)T_{n-1}.
\]
This proves Theorem~\ref{main} and completes Corollary~\ref{all}.
\end{proof}

\section{Examples and scope}
At $p=7$, $q_7(3)=104\equiv6\pmod7$. With $n=1$ the answer is $6$ modulo seven. At $n=4$ the central binomial coefficient is $70$ and the answer is $6\cdot6\cdot7\equiv0\pmod7$ because $T_3=7$. Thus the original numerator is divisible by $7^5$. At $n=7$ the factor of seven instead occurs in $n$. The result gives $-6\cdot6\cdot141\equiv6\pmod7$. Neither example requires division by a nonunit in the proof.

The restriction on $p$ matters. For $p=5$ and $n=1$ the numerator $S_5-5S_1$ has valuation one, so the normalized difference is not integral. Theorem~\ref{univ} still holds at five, but the two cube roots in \eqref{choices} are then exchanged by Frobenius. The unweighted quadratic-form problem mentioned in \cite[Remark~67]{sun} is outside the two assertions proved here.

\section{Code and reproducibility}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C67}. From the archive root run \texttt{python3 replay.py --paper 67} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.

The proof uses no numerical range as a hypothesis. Run \texttt{python3 verify.py} with SymPy and assertions enabled. It checks the rational identities, both substitutions and the pairing at small lengths. It separately tests the normalized congruence by integer arithmetic at split primes through $199$ for the multipliers specified in the log, including a multiplier with three successive carries. The code also checks the examples and the excluded prime. Two additional programs, \texttt{audit\_symbolic.py} and
\texttt{audit\_numeric.py}, check the rational substitutions and
the normalized quotient respectively. The latter checks $13266$
cases with $pn\le40000$ at $p=7,13,19,31,37$ by retaining the
factorial units and their valuations separately. These supplementary
checks use a CPU.

\section{Provenance statement}
This research manuscript was prepared with substantial assistance from OpenAI's ChatGPT and Codex in developing the argument, drafting and computational checking. It extends a joint research project. The certificate in Section~\ref{diag} comes from MK-Henry's formal proof \cite{henry}. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.

\end{document}